\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,top=.99in,bottom=1.01in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,enumitem}
\usepackage{tikz,fancyhdr}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{183349}
\definecolor{sea}{HTML}{00645F}
\definecolor{brick}{HTML}{A94426}
\definecolor{mist}{HTML}{E5F2F0}
\definecolor{sand}{HTML}{FBECE4}
\usepackage[colorlinks,allcolors=sea,bookmarksnumbered=true]{hyperref}
\newcommand{\authorname}{Ayu Tukimiya}
\author{\authorname}
\hypersetup{pdftitle={Exact sampling and Markov degree for binary panels with fixed margins and adjacent overlaps},pdfauthor={\authorname}}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.65em}
\setlist[description]{leftmargin=0pt,labelsep=.4em}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -1ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\large\bfseries\color{ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.5ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\color{ink}\raggedright}}
\makeatother
\newtheoremstyle{result}{8pt}{8pt}{\itshape}{}{\normalfont\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem*{blockresult}{Corollary (Compressed input)}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\bs}{\{0,1\}}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Ostar}{O^{*}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\RP}{\mathsf{RP}}
\newcommand{\shP}{\#\mathsf P}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{sea}#1.}\enspace}
\newcommand{\figblock}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering#1\par\smallskip\raggedright\small\refstepcounter{figure}\textbf{\color{sea}Figure \thefigure.} #2\end{minipage}\par\medskip}
\newcommand{\tabblock}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.13}#1\par\smallskip\raggedright\refstepcounter{table}\textbf{\color{sea}Table \thetable.} #2\end{minipage}\par\medskip}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{empty}
{\raggedright\LARGE\bfseries\color{ink}
Exact sampling and Markov degree for binary panels with fixed margins and adjacent overlaps\par}
\medskip
\noindent{\large\color{sea}\authorname}\par
\medskip
\begingroup\small
\noindent\textbf{Abstract.}
We study binary panels with fixed row sums, column sums and overlaps between adjacent columns. In ecological censuses, these constraints fix the numbers of arrivals and departures but allow species identities to vary.
For $H$ individual changes, our uniform sampler takes $\Ostar(2^H)$ preprocessing and polynomial expected time per draw. A greedy basis minimizes counter-box volume among linearly sufficient nonnegative integer statistics additive over adjacent pairs. Grouping rows by remaining sum and last bit also yields the exact distribution of immediate reversals.
Feasibility is NP-complete and counting is $\shP$-complete even with one presence per column and two runs per row. For row-pattern frequencies, fixing the row-score distribution alongside adjacent margins forces exponential Markov degree growth in the number of columns on the interval submodel and at least exponential growth in general. We also obtain an exponential lower bound on primitive degree for the Coons--Zucal degree and curvature constraints.
In Portal Project data, checkerboard switches leave some annual fibers disconnected, and immediate reversals exceed conditional expectations even after adjustment for endpoints and species-specific persistence.
\par\endgroup
\section{A conditional question about turnover}\label{sec:intro}

How often does a newly detected species disappear at the next census, or a missing species return after one absence? These events require a gain or a loss in the first place. Randomizing a survey while fixing only prevalence and richness changes the number of opportunities for such reversals.

Consider $n$ labelled rows observed on $T$ ordered occasions. Write $X_{it}=1$ for a detection. We fix
\begin{equation}\label{eq:model}
 r_i=\sum_{t=1}^T X_{it},\qquad c_t=\sum_{i=1}^n X_{it},\qquad
 d_t=\sum_{i=1}^n X_{it}X_{i,t+1}\quad(1\le t<T).
\end{equation}
Let $\F(r,c,d)$ be the set of such binary matrices and $N=|\F(r,c,d)|$.
At boundary $t$ the counts of $00,01,10,11$ transitions are the entries of
\begin{equation}\label{eq:edges}
 M_t=\begin{pmatrix}
 n-c_t-c_{t+1}+d_t & c_{t+1}-d_t\\
 c_t-d_t & d_t
 \end{pmatrix}.
\end{equation}
Thus gains and losses are both fixed. Figure~\ref{fig:three} shows how the number of immediate reversals can still vary. A standard two-row update may be unable to change the panel at all. In our 2015 field example the only alternative changes four rows at once (Figure~\ref{fig:pair}).

\figblock{%
\begin{tikzpicture}[x=.395cm,y=.395cm]
\foreach \offset/\ones/\val in {0/{1/1,2/1,4/1,5/1,2/2,3/2,4/2,3/3}/2,
8/{2/1,3/1,4/1,5/1,1/2,2/2,4/2,3/3}/3,
16/{1/1,2/1,3/1,4/1,2/2,4/2,5/2,3/3}/3}{
  \begin{scope}[xshift=\offset*.395cm]
  \foreach \i in {1,2,3} \foreach \j in {1,...,5}
    \fill[black!10] (\j,-\i) rectangle ++(.94,.94);
  \foreach \j/\i in \ones \fill[sea] (\j,-\i) rectangle ++(.94,.94);
  \node[below] at (3.47,-3.1) {\small $R=\val$};
  \end{scope}
}
\end{tikzpicture}
}{\label{fig:three}The complete fiber for $r=(4,3,1)$, $c=(1,2,2,2,1)$ and $d=(1,1,1,1)$. Dark cells are ones. The total $R$ of $010$ and $101$ windows has upper tail $2/3$ at three.}

\subsection{The law and its interpretation}

One statistical justification is the joint exponential family
\begin{equation}\label{eq:exp}
 \Pr_{\alpha,\beta,\gamma}(X=x)
 \ \propto\ \exp\{\alpha^\top r(x)+\beta^\top c(x)+\gamma^\top d(x)\}.
\end{equation}
The row parameters allow different prevalences. The column parameters allow common occasion effects. The adjacent interaction can change by boundary and is shared across rows. This is a binary graphical loglinear Rasch model with a path of local dependencies \cite{kreiner}. Conditional on \eqref{eq:model}, the nuisance parameters cancel and the distribution on \emph{labelled} matrices is uniform. The calculations below also apply if conditional uniformity is adopted directly. They need no estimate of $(\alpha,\beta,\gamma)$.

For a prespecified upper-tail statistic $S$, draw $B$ independent uniform matrices conditional on the observed summaries. With independent randomness the observed value and the $B$ simulated values are exchangeable under the null. Hence
\begin{equation}\label{eq:p}
 p_{\rm MC}=\frac{1+\#\{j:S(X^{(j)})\ge S(X^{\rm obs})\}}{B+1}
\end{equation}
is super-uniform. Indeed the numerator is the rank from the top with ties placed last, which can only increase a randomly tie-broken rank \cite{phipson}. Exact sampling makes this a finite-sample test. Its reported rank can differ from the full conditional tail probability.

\subsection{What the algorithms and lower bounds establish}

Unless stated otherwise, rows and times are explicit. We count bit operations with random access to stored tables, charging for address lengths. The notation $\Ostar$ suppresses factors polynomial in $n,T$. Counts need at most $nT+1$ bits. We use independent fair bits for sampling.

First check dimensions, integer bounds on $r,c$, equality of total sums and nonnegativity in \eqref{eq:edges}. Check any prescribed bits against all-zero and all-one rows before removing those rows. Deduct their contributions and repeat the margin checks. If no rows remain or $T=1$, the answer is immediate. We reuse $n,r,c,d$ for the reduced instance unless specified otherwise.

\begin{itemize}
\item Section~\ref{sec:grid} scans each row one bit at a time. For
$H=\sum_{t<T}(M_t(0,1)+M_t(1,0))$ the algorithm needs at most $\Ostar(2^H)$ preprocessing. The sparse table also handles binary-encoded block lengths. We minimize a finer product bound and give a polynomial-space alternative for the explicit input.
\item Section~\ref{sec:columns} gives a complementary column recursion. It yields both independent samples for arbitrary statistics and the exact distribution of immediate reversals.
\item Section~\ref{sec:hard} gives a parsimonious reduction even when $c_t=1$. Supplying an observation does not remove the worst-case obstruction to sampling unless $\NP=\RP$.
\item Section~\ref{sec:markov} proves an exponential lower bound on the degree needed to connect all row-pattern count tables. Even the one-interval submodel has degree $2^{\Theta(T)}$. Appendix~\ref{app:curvature} applies the construction to a question on degree and curvature constraints in graphs \cite{cz}.
\item Section~\ref{sec:data} compares conditional tests and rejection costs on annual survey panels. The examples also show when conditioning leaves little variation.
\end{itemize}

\subsection{Relation to earlier work}\label{sec:related}

\lead{Ecological null models}
Species co-occurrence studies use fixed margins and checkerboard counts \cite{stone,miller}. Temporal applications include the bird assemblage analysis of Korňan, Svitok and Krištín \cite{kornan}. Cyclic shifts retain each row's circular profile, with consequences for temporal null models discussed by Kalyuzhny \cite{kalyuzhny}. Independent shifts generally change both $c$ and $d$. For single sequences, tests of Markov order use surrogates preserving transition counts \cite{pethel}. Independent row-wise surrogates need not preserve the totals at a given census. Our conditioning fixes aggregate turnover on a linear time axis. It allows each species' autocorrelation to vary.

\lead{Fixed margins and time dependence}
Network methods for exact tests sum over paths representing tables \cite{mehta}. The recursion of Miller and Harrison \cite[Theorem 3.1]{miller} exploits exchangeability among equal residual totals. We retain this idea, splitting each group by its previous bit to enforce \eqref{eq:edges}. Exact conditional inference for longitudinal Rasch-type designs also leads to fixed-margin sampling problems \cite{draxler}. Panova \cite{panova} and Liu and Meng \cite{liu} report $\shP$-completeness for ordinary binary margins under polynomial-time Turing reductions. Our hardness results concern a different restriction. Ordinary margins with $c_t=1$ alone give the elementary multinomial count $T!/\prod_i r_i!$.

\lead{Markov bases}
The conditional sampling framework of Diaconis and Sturmfels \cite{ds} relates connectivity of integer tables to binomial generators. For adjacent transition tables alone, the underlying path model is decomposable and admits degree-two swaps \cite{dobra,hara}. Swapping suffixes after a meeting can change row totals. We specify the extra statistic explicitly below, so that the degree claim concerns a linear model on word counts. A large Markov degree limits universal move sets. It says little by itself about the mixing of a particular data-dependent chain \cite{update}.

\lead{Tomography and coloring}
Fixed interval lengths and pointwise coverage are central to the Length Offsets construction of Bosboom et al.\ \cite{bosboom}. We identify its nested-panel consequence in Section~\ref{sec:hard}. With unit column totals, contracting identical columns instead gives a weighted path coloring problem related to Bentz \cite{bentz}. Our reduction uses unrestricted colors, two blocks per color and distinct target totals. The Markov-degree proof uses an interval representation related to three-direction tomography \cite{brunetti,xray} and the theory of three-way tables \cite{dlo}.

\section{Counting with selected transition cells}\label{sec:grid}

A usual subset recursion can assign whole switch patterns to rows. When every switch has its own coordinate, summing over residual subsets and their submasks can take $\Ostar(3^H)$ time. We avoid the submask loop by recording a partially constructed row. First we determine which transition cells need counters at all.

\subsection{A minimum product of counter ranges}

For a word $w\in\bs^T$ let $s(w)=\sum_t w_t$ and let
$e_{tab}(w)=\one\{(w_t,w_{t+1})=(a,b)\}$. Define the spaces of functions on the full binary cube
\[
 \V=\operatorname{span}_{\Q}\bigl(\{1\}\cup\{w_t\}_{t=1}^T\cup
                  \{w_tw_{t+1}\}_{t=1}^{T-1}\bigr),
 \qquad U=\operatorname{span}_{\Q}\{1,s\}.
\]
Equivalently, $\V$ consists of sums of functions of adjacent pairs. The displayed multilinear monomials are independent, as can be seen by evaluating on the zero word, the singletons and the adjacent pairs. Thus $\dim\V=2T$ and $\dim(\V/U)=2T-2$. The summaries define a functional $D$ on $\V$ by
\[
 D(1)=n,\quad D(w_t)=c_t,\quad D(w_tw_{t+1})=d_t.
\]
If the margins are realizable, $D(f)$ is the sum of $f$ over the rows. The definition makes sense even before feasibility is known.

Call a list $\mathcal B$ of nonnegative integer-valued functions in $\V$ sufficient here if its classes span $\V/U$. With the row scores fixed, enforcing their aggregate targets $D(f)$ enforces the full summaries. A counter decreasing from $D(f)$ to zero gives the rectangular volume
\[
 G(\mathcal B)=\prod_{f\in\mathcal B}(1+D(f)).
\]
We optimize this specific bound. The counters must be common to all rows, nonnegative on \emph{every} word and sufficient by linear span. This criterion does not measure how many states a sparse search actually visits.

\begin{theorem}[Minimum counter box]\label{thm:greedy}
Sort the $4(T-1)$ transition indicators by nondecreasing target $M_t(a,b)$, breaking ties arbitrarily. Start with $1,s$ and retain each indicator that increases the rank until it reaches $2T$. The retained indicators $\mathcal B_*$ minimize $G$ over all sufficient lists above. In particular
\begin{equation}\label{eq:volume}
 G_*=G(\mathcal B_*)\le G_{\rm sw}
 =\prod_{t<T}(1+M_t(0,1))(1+M_t(1,0))\le 2^H .
\end{equation}
\end{theorem}

\begin{proof}
We first show that every nonnegative integer-valued $f\in\V$ is a nonnegative \emph{integer} combination of transition indicators. Its multilinear coefficients are integral by the evaluations just described. Assign each term to an edge containing its variables. This gives integer edge costs $q_t(a,b)$ on the layered binary path, possibly negative, whose sum along each word is $f(w)$.

Set $p_T=0$ and compute $p_t(a)=\min_b(q_t(a,b)+p_{t+1}(b))$ for $t=T-1,\ldots,2$. As in shortest-path reweighting \cite{johnson}, put
\[
 \widehat q_1(a,b)=q_1(a,b)+p_2(b),\qquad
 \widehat q_t(a,b)=q_t(a,b)+p_{t+1}(b)-p_t(a)\quad (t\ge2).
\]
The first cost is the minimum of $f$ over words starting with $ab$, hence nonnegative. The others are nonnegative by the recursion. These integer costs telescope to $f$ along each path, including when $T=2$.

If $D(f)\le u$, every indicator used has target at most $u$, since its coefficient is at least one and all cell targets are nonnegative. Conversely each indicator is admissible. Thus at every threshold $u$ the two families span the same subspace of $\V/U$. The $j$th greedy target is the least threshold at which this rank reaches $j$ \cite{edmonds}. The ordered targets are therefore componentwise minimal among bases. Extra functions in a spanning list cannot reduce the product.

Finally $e_{t01}-e_{t10}=w_{t+1}-w_t$. Together with $s$ these differences recover all singleton coordinates. Subtracting $e_{t10}$ from $w_t$ gives $w_tw_{t+1}$. Thus the switch indicators constitute a basis modulo $U$. The last inequality in \eqref{eq:volume} uses $1+j\le 2^j$ for nonnegative integers $j$.
\end{proof}

Exact rank selection takes polynomial bit time. The choice can matter exponentially. If $n\ge3$, $c_t=1$ and $d_t=0$ throughout, then $G_{\rm sw}=4^{T-1}$ and $G_*=2^{T-1}$. Only the $T-1$ cells $11$ have zero target, so at least $T-1$ of the $2T-2$ retained targets are positive. Taking $11$ and $01$ at each boundary attains the bound, since their sum gives $w_{t+1}$ and $s$ recovers $w_1$.

\subsection{A binary decision at each cell}

\begin{theorem}[Direct generation]\label{thm:row}
Counting, emptiness testing and construction of an exact uniform sampler take $\Ostar(G_*)$ time and space. After preprocessing, a rank can be decoded in polynomial time, so each independent draw takes polynomial expected time. The same bounds apply with arbitrary individual bits pinned.
\end{theorem}

\begin{proof}
Fix any order of the labelled rows. Write $b_f=D(f)$ for $f\in\mathcal B_*$. A state consists of a position in row-major order, the remaining vector $a\in\prod_f\{0,\ldots,b_f\}$, the number $u$ of ones used in the current row and its last bit, with a special start marker. Initially $a=b$ and $u=0$.

When appending $y$ in position $t$, require that $y$ agree with any pin and that
\[
                 u+y\le r_i\le u+y+T-t .
\]
If $t>1$ and the previous bit is $v$, decrement the coordinate for $e_{t-1,v,y}$ if selected. Reject a negative residual. After the last bit, reset the row information. At the end accept exactly if $a=0$. These rules enforce the row scores, and sufficiency gives the other margins. Each matrix follows exactly one accepting path.

Compute completion counts backwards by adding child counts, with terminal values zero or one. There are $O(nT^2G_*)$ states. Store two child addresses and the zero-branch count at each node. Addresses take $O(\log(2+nT^2G_*))$ bits and counts at most $nT+1$ bits. A rank in $[0,N)$ follows the zero branch if it is below that count. Otherwise subtract the count and follow the one branch. This partitions the rank interval exactly \cite{jvv} and takes $nT$ table steps.

For $N=1$ take rank zero. Otherwise draw $\lceil\log_2 N\rceil$ fair bits and retry if the integer is at least $N$. This takes fewer than two trials in expectation. A fixed bound on fair bits would allow only dyadic probabilities, excluding $1/3$ in Figure~\ref{fig:three}.
\end{proof}

\lead{Additional within-row restrictions}
One can attach a deterministic automaton for the current row to the state. If the automaton has polynomially many states, the $\Ostar(G_*)$ guarantee still holds. For example one may record the number of $11$ transitions seen so far and test its prescribed value at the row end. A tally of reversals needs only the last two bits and a running total up to $n(T-2)$. Recording that tally across rows yields the full histogram with polynomial overhead.

\lead{Switch interpretation}
For switch counters, target gains minus losses give the increments in column totals. The sum of row scores fixes the common shift, so the row recursion can omit the initial column total.

\subsection{Block lengths given in binary}\label{sec:blocks}

If $c_t=c_{t+1}=d_t$, columns $t$ and $t+1$ agree in every realization. Contract such stretches and let $L_1,\ldots,L_q$ be their positive lengths. Write $C$ for the block totals and $D$ for the adjacent overlaps between blocks. Here we allow the input to specify $(L,C,D,r)$ directly, with the lengths and scores in binary. A solution is returned in the same compressed format. Its $i$th row must have weighted score $s_L(w)=\sum_j L_jw_j=r_i$.

\begin{blockresult}
Replace $s$ by $s_L$ in the greedy rule on $q$ positions, obtaining volume $G_L$. Then $G_L=G_*$ for the expanded instance and
\[
        G_L\le 2^H .
\]
The sparse table of Theorem~\ref{thm:row} requires $O^*(G_L)$ time and space with polynomial factors in the \emph{compressed} input length, and polynomial expected time per compressed sample.
\end{blockresult}

\begin{proof}
For $q=1$ check $r_i\in\{0,L_1\}$ and $\#\{i:r_i=L_1\}=C_1$. The empty list has volume one, as do the expanded switch counters. For $q\ge2$ Theorem~\ref{thm:greedy} applies with $s_L$, since $\sum_jL_j>0$ fixes the common shift left by the bit differences.

Restriction to block-constant words maps the expanded function space onto the compressed one and sends $s$ to $s_L$. It preserves targets because $c_t=c_{t+1}=d_t$ inside each block. Thus restricting an expanded basis gives $G_L\le G_*$. The kernel has dimension $2(T-q)$. The two switch indicators at each internal boundary form a basis of this kernel, being independent members of the switch basis and zero on block-constant words. Lift a compressed basis to the block boundaries and adjoin these zero-target indicators. This gives $G_*\le G_L$.

In a block step increment $u$ by $L_jy$ and use the remaining total length for the feasibility check. A dense index for $u$ could cost $\sum_jL_j$ entries. We bound the number of reachable values. Fix the layer, residual vector and last bit. Pad the current partial row with zeros to the end. Together with all completed rows this determines the \emph{aggregates} of the selected indicators from the counters, since the padding contributions depend only on the position and last bit.

The selected indicators together with $1$ span a subspace of codimension one. Some singleton $w_a$ completes them to a basis because their span excludes $s_L$. Its aggregate has at most $n+1$ values. Given that aggregate, linearity determines the sum of weighted scores of the completed and padded rows. Subtracting the completed scores recovers $u$. Hence each layer has at most $2(n+1)G_L$ reachable states. Keys and counts have polynomial bit length in the compressed input. A balanced search tree per layer therefore suffices for deterministic preprocessing.
\end{proof}

After maximal contraction $q\le H+1$. In a feasible panel, each nonconstant row uses at least one switch, so there are at most $H$ such rows. Materializing a full uncompressed output takes additional time proportional to its size. The polynomial-space result below uses the original, explicit time scale.

\subsection{Streaming the box in polynomial space}

\begin{proposition}\label{prop:stream}
Counting and decoding a given rank take deterministic $\Ostar(G_*)$ time and polynomial space. On a nonempty fiber, one exact uniform draw takes expected $\Ostar(G_*)$ time and polynomial space.
\end{proposition}

\begin{proof}
For row $i$ let $\W_i$ be its words of weight $r_i$ consistent with any pins. Put
\[
 P(x)=\prod_i\left(\sum_{w\in\W_i}\prod_{f\in\mathcal B_*}x_f^{f(w)}\right),
 \qquad K=\sum_f b_f .
\]
Then $N=[x^b]P(x)$. A finite-difference form of multivariate coefficient extraction \cite{schauz}, related to inclusion--exclusion for partitions \cite{bhk}, gives
\begin{equation}\label{eq:diff}
 N=\frac{1}{\prod_f b_f!}
 \sum_{0\le a\le b}(-1)^{K-|a|}
 \left(\prod_f\binom{b_f}{a_f}\right)[z^K]P(za),
 \qquad |a|=\sum_f a_f .
\end{equation}
Indeed, the alternating sum in one coordinate annihilates powers below $b_f$ and sends the power $b_f$ to $b_f!$. Among monomials of total degree $K$ only $x^b$ survives. This also covers $b_f=0$.

At each grid point evaluate each row factor by a two-state path recursion, tracking row weight and degree through $K$. A selected transition contributes $za_f$, all others one. Multiply the factors modulo $z^{K+1}$ and discard the point after adding its contribution. Disjointness of the selected cells at each boundary gives $K\le n(T-1)$. Each $[z^K]P(za)$ is at most $2^{nT}n^K$. The binomial weights sum to $2^K$, so even partial sums in the numerator have absolute value at most $2^{nT+K}n^K$. All intermediate integers have polynomial bit length.

Recomputing counts with successive prefix pins decodes any given rank with polynomial overhead. For a fresh draw, generate a rank as in Theorem~\ref{thm:row} and repeat the decoding.
\end{proof}

\section{Following groups of rows through time}\label{sec:columns}

The grid method is attractive for few changes. For short panels with many changes, the following recursion often visits fewer states. It works in the original time order or its reversal. Arbitrary sorting of columns would break adjacency.

\subsection{Completion counts and sampling}

Use the contraction in Section~\ref{sec:blocks} with block lengths $L_1,\ldots,L_q$. Index $D_j$ by the block immediately after the boundary, with $D_1=0$. Write $C_j$ for its column total. The lengths must be charged to the row totals.

Immediately before a block let $h_{ab}$ be the number of rows needing $a$ more ones and having previous bit $b$. Begin with the observed row totals and fictitious previous bits zero. For block $j$, let $k_{ab}$ count the rows of group $(a,b)$ that will be one throughout the block. The conditions are
\begin{equation}\label{eq:allocation}
 0\le k_{ab}\le h_{ab},\qquad
 \sum_a k_{a1}=D_j,\qquad \sum_a k_{a0}=C_j-D_j .
\end{equation}
Each group sends $k_{ab}$ rows to $(a-L_j,1)$ and $h_{ab}-k_{ab}$ to $(a,0)$, adding contributions to like destinations. Write $g_j(h,k)$ for the result. Disallow any occupied destination whose residual is outside $[0,\sum_{\ell>j}L_\ell]$.

\begin{proposition}[Grouped recursion]\label{prop:column}
The number of labelled suffix completions is
\begin{equation}\label{eq:hist}
 F_j(h)=\sum_k \underbrace{\left(\prod_{a,b}\binom{h_{ab}}{k_{ab}}\right)}_{W(h,k)}
                   F_{j+1}(g_j(h,k)),
\end{equation}
with terminal value one if all residuals vanish and zero otherwise. Select $k$ with probability proportional to the summand and independently choose uniform subsets of the indicated sizes in the actual groups. The resulting labelled matrix is uniform.
\end{proposition}

\begin{proof}
Fix any labelled prefix in the state. Any two choices of labels realizing the same $k$ are related by permutations within the groups. Applying these permutations to future bits is a bijection of suffixes, since all relevant information from a row's past is its remaining total and last bit. This proves \eqref{eq:hist}. A particular labelled extension has probability $F_{j+1}/F_j$ because the $W(h,k)$ choices cancel the multiplicity. These ratios telescope to $1/N$.
\end{proof}

For example, in Figure~\ref{fig:three} the first column may fall on the row of total four or the row of total three. The completion counts are two and one. Sampling uniformly among feasible choices at that step would bias the distribution.

\lead{Cost and implementation}
With $A=\max_i r_i$ and $p=2(A+1)$ there are at most $\binom{n+p-1}{p-1}$ histograms per layer and $(n+1)^p$ allocations per histogram. The bit complexity is polynomial for bounded $A$. Complementing the matrix sends $r_i$ to $T-r_i$, $c_t$ to $n-c_t$ and $d_t$ to $M_t(0,0)$, giving the analogous result for bounded numbers of absences. For fixed $n$, describing a state with the $n$ individual residuals and bits already gives polynomial complexity in $T$.

We enumerate splits separately for $b=0$ and $b=1$ and cache each side by the sorted residual multiset on that side. Blocks requiring impossible residuals are discarded before the two lists are combined. Recording the cumulative integer masses of the live allocations permits binary search when drawing. The implementation builds these lists on first use. The alternative of recording every list during preprocessing gives polynomial expected time per sample even when the number of choices is large.

\lead{Fixed endpoints}
Before removing constant rows, check that each prescribed endpoint column has the required total and agrees with those rows. If both endpoints belong to one block they must agree. A conflict gives zero completions. For a prescribed first column $p$ on the remaining rows, initialize the previous bits to $p$ and set $D_1=C_1$. Since $\sum_i p_i=C_1$, \eqref{eq:allocation} selects every prescribed one and no prescribed zero. For a prescribed final column, subdivide each group by its final bit, retain the tag through every split and force that bit on the last block. Permutations stay within tagged groups, so the proof still applies. Section~\ref{sec:data} uses both endpoints.

\subsection{An exact distribution from pairs of transitions}\label{sec:lag}

Let $A_t=\{i:X_{it}\ne X_{i,t+1}\}$. Define
\[
 R=\sum_{t=1}^{T-2}|A_t\cap A_{t+1}|,\qquad
 L=\sum_{t=1}^{T-2}\sum_i X_{it}X_{i,t+2}.
\]
The first counts $010$ and $101$ windows, each once. A $111$ window contributes only to $L$. For three bits $a,b,c$, the reversal indicator is
\[
                (1-a)b(1-c)+a(1-b)c=b-ab-bc+ac .
\]
Summing over rows and windows gives
\begin{equation}\label{eq:lag}
 L-R=\sum_{t=1}^{T-2}(d_t+d_{t+1}-c_{t+1}).
\end{equation}
Fixing $c,d$ alone makes the two upper-tail tests identical. Under a tilt of \eqref{eq:exp} by $\exp(\theta L)$, positive $\theta$ favors more immediate reversals.

View \eqref{eq:hist} as a layered graph. A live arc specifies an allocation from a reachable state to a state with positive completion count. Keep distinct allocations separate. Suppose arc $e$ fills a block of length $\ell$ and arc $f$ fills the next block. Write $h^e,k^e$ and $h^f,k^f$ for their respective starting histograms and allocations. In each intermediate group $g=(a,b)$ of size $m_g=h^f_{ab}$, let $u_g(e)$ count rows that just switched and $v_g(f)$ rows switching next. At the two block boundaries these counts are
\[
\begin{array}{ll}
 u_{a,1}=k^e_{a+\ell,0}, & u_{a,0}=h^e_{a,1}-k^e_{a,1},\\[2pt]
 v_{a,1}=h^f_{a,1}-k^f_{a,1}, & v_{a,0}=k^f_{a,0}.
\end{array}
\]
Missing entries are zero. Apply the formulas within each final-bit tag when present. Reset $u$ to zero after the first block or a block of length $\ell\ge2$. A long block ends with two equal bits. On entry, count any reversal centered on the preceding singleton block \emph{before} resetting.

\begin{theorem}[Reversal distribution]\label{thm:reverse}
Initialize a first arc $e$ with polynomial $P_e(z)=W(e)$, its multiplicity in \eqref{eq:hist}. Propagate in time by
\begin{align}
 B_{m,u,v}(z)&=\sum_{j=0}^{v}\binom uj\binom{m-u}{v-j}z^j,\label{eq:local}\\
 P_f(z)&=\sum_{e:\,\mathrm{head}(e)=\mathrm{tail}(f)}
 P_e(z)\prod_g B_{m_g,u_g(e),v_g(f)}(z).\label{eq:join}
\end{align}
Here out-of-range binomial coefficients are zero. Summing $P_f$ over the final arcs gives $\sum_{X\in\F}z^{R(X)}$. After the live graph is available, the work is polynomial in $n,T$ per arc and per ordered pair of consecutive arcs.
\end{theorem}

\begin{proof}
For any labelled prefix ending with $e$, there are exactly $\binom{u_g}j\binom{m_g-u_g}{v_g-j}$ choices in group $g$ producing $j$ immediate reversals on the next transition. Choosing switches determines the entire extension within that group. The groups are disjoint. Their polynomials multiply and the counts depend on the incoming arc only through $u_g$. This proves the propagation by induction. In particular $B_{m,u,v}(1)=\binom mv$ already accounts for the outgoing multiplicity. Multiplying by $W(f)$ a second time would overcount. Degrees are at most $n(T-2)$ for $T\ge2$, and each final coefficient is at most $N$.
\end{proof}

For $N=0$ return the zero polynomial. Otherwise we merge messages at each state with the same $u$ and evaluate at $z=N+1$. Each labelled prefix on a live arc has a completion, so at most $N$ such prefixes occur at any layer. Evaluated messages thus have $O((1+nT)\log(N+1))$ bits. The final base-$(N+1)$ digits give the exact frequencies. For statistics depending on many labelled pairs we use Proposition~\ref{prop:column} directly.

\lead{Which reversal occurred?}
To separate the counts of $010$ and $101$, use $z_1$ in \eqref{eq:local} for groups whose current bit is one and $z_0$ for groups whose current bit is zero. This gives their joint polynomial. One may set $z_1=z$ and $z_0=z^{U+1}$, where
\[
            U=\sum_{t=1}^{T-2}\min\{M_t(0,1),M_{t+1}(1,0)\}.
\]
Each $010$ uses both a gain and the subsequent loss, so its total is at most $U$. The remainder and quotient of the resulting exponent upon division by $U+1$ recover the two counts. Its range is polynomial in $n,T$.

\section{Hardness with one presence per column}\label{sec:hard}

Suppose $c_t=1$ throughout. A matrix is a word of row labels, and $d_t$ specifies whether two consecutive labels agree. After contraction we must properly color a path, each vertex weighted by its block length, with total weight $r_i$ in color $i$. Bentz \cite[Theorem 2 and discussion]{bentz} reduces 3-Partition to weighted coloring on isolated vertices and discusses joining them using lists. We need no lists. If the number of blocks equals the number of positive row totals, each positive row gets one block. Comparing the two multisets of lengths suffices, and the count is the product of factorials of the multiplicities when they match. Allowing two blocks per row changes this conclusion.

\begin{theorem}\label{thm:hard}
Feasibility of \eqref{eq:model} is $\NP$-complete and counting is $\shP$-complete under parsimonious reductions. This holds for unit column totals, pairwise distinct positive row totals and $2n$ maximal blocks of pairwise distinct lengths satisfying $\max_j L_j<\min_i r_i$. These conditions force exactly two runs of ones in each row of every solution.
\end{theorem}

\begin{proof}
Use Numerical 3-Dimensional Matching with distinct integers. Given sets $X,Y,Z$ of $n$ positive integers each, match one element from each into triples summing to $B$ with every element used once. The strong parsimonious hardness result of the MIT Hardness Group et al.\ \cite[Theorem 3]{tetris} allows polynomially bounded, distinct inputs. We take $n\ge2$ and the sum of the input numbers to be $nB$. If an element is at least $B$, one may output a fixed no-instance from the same construction, for example $X=\{1,2\}$, $Y=\{3,4\}$, $Z=\{5,9\}$, $B=12$.

Put $M=4B+1$. Give the row indexed by $x\in X$ total
\[
                  r_x=3M+B-x.
\]
Use consecutive blocks of lengths $M+y$ for $y\in Y$, followed by blocks of lengths $2M+z$ for $z\in Z$. Set $d_t=1$ inside blocks and zero at every join. The total length equals $\sum_x r_x$. Only the join between the two families could put the two blocks of a matching triple next to each other. Choose $y_*,z_*$ with $y_*+z_*\notin B-X$, and put them last and first in their respective families. Such a pair exists. The sumset $Y+Z$ contains at least $2n-1>n$ values by increasing one summand and then the other through their sorted orders.

Each row needs at least two blocks because every block is shorter than every row total. Thus each receives exactly two. Two $Y$ blocks are too short and two $Z$ blocks too long, so their lengths must sum as
\[
             (M+y)+(2M+z)=3M+B-x .
\]
The row assignment therefore decodes a matching. Conversely a matching assigns the blocks uniquely and respects every join, including the chosen incompatible join. The two maps are polynomial and inverse. The expanded time horizon is polynomial by strong hardness. A matrix is a polynomially checkable witness, and guessing its bits once gives membership in $\shP$.
\end{proof}

\begin{corollary}[A supplied observation]\label{cor:rp}
Unless $\NP=\RP$, no randomized algorithm on all such observed matrices generates an exact uniform sample in expected polynomial time. Even polynomial time with total variation error at most $1/4$ would imply $\NP=\RP$.
\end{corollary}

\begin{proof}
For a Boolean formula $\phi(z)$ introduce a selector $s$ and form
\[
            \left(\neg s\land\bigwedge_i\neg z_i\right)\lor(s\land\phi(z)).
\]
There is a known assignment with $s=0$. The alternatives correspond to satisfying assignments of $\phi$. Encode each gate of fan-in at most two by an equivalence and require output one. This gives clauses of length at most three with unique gate extensions. Simplify repeated literals and pad short clauses with fresh false variables if needed. Three such variables can be forced jointly to zero by seven clauses excluding the other assignments. The parsimonious reductions from 3-SAT in \cite[Theorem 3]{tetris} and Theorem~\ref{thm:hard} map solutions in polynomial time in both directions. In particular we can construct the observed matrix from the known assignment.

Accept only a different valid matrix. On a yes-instance the alternatives together have uniform mass at least $1/2$. A polynomial-time sampler with total variation error at most $1/4$ thus succeeds with probability at least $1/4$. For an exact sampler, stop after four times its polynomial expectation bound. Markov's inequality bounds the timeout probability by $1/4$, again leaving success probability at least $1/4$. Three independent trials give success probability at least $1-(3/4)^3>1/2$ with no false positives.
\end{proof}

\lead{An inherited one-run case}
A different restriction follows from the Length Offsets reduction of Bosboom et al.\ \cite[Theorems 2.4 and 3.1]{bosboom}. In their construction all intervals cover a common central point. The target coverage increases weakly to $n$ and then decreases weakly. Prescribing $d_t=\min(c_t,c_{t+1})$ forces inclusion of the smaller support in the larger at every boundary. Thus each row is an interval, and conversely any interval solution with that coverage gives the prescribed overlaps. Distinct lengths identify the labelled rows. This transfers their hardness to nested panels with varying column totals. Theorem~\ref{thm:hard} deals with constant unit totals, where one run per row is easy.

\lead{Why a maximum-change bound is insufficient}
In Theorem~\ref{thm:hard}, a boundary has at most one gain and one loss, yet $H=4n-2$. The single-exponential guarantee in Section~\ref{sec:grid} depends on the \emph{sum} over boundaries. It gives no claim of polynomial time for a fixed maximum alone.

\section{Exponential Markov degree}\label{sec:markov}

\subsection{The linear statistic on word counts}

Let $z_w$ count rows equal to $w\in\bs^T$ and put $n_j=\#\{i:r_i=j\}$. The matrix $A_T$ has one column per word. That column records the score indicators $\one\{s(w)=j\}$ for $0\le j\le T$, the individual bits and the adjacent products. Thus $A_T z=( (n_j)_j,c,d)$. A nonnegative integral solution lifts to exactly
\begin{equation}\label{eq:lift}
               \frac{\prod_{j=0}^T n_j!}{\prod_w z_w!}
\end{equation}
labelled matrices with the specified row totals. In particular uniform sampling of count tables would generally give the wrong distribution.

This representation connects the problem directly to factorially weighted integer fibers. Add a redundant row of ones to $A_T$ and use unit activities. For fixed $T$, Theorem A of Tukimiya \cite{tukimiya} would give a draw of the \emph{compressed} word counts in expected bit time quasi-linear in the binary length of their input margins. Conditional on these counts one can permute the multiset of words uniformly within each score class. This comparison requires fixed $T$. Our algorithms allow $T$ to vary and their proofs are independent of that result.

A move is an integer vector $v$ in the kernel of $A_T$. Its degree is $\sum_w v_w^+=\sum_w v_w^-$. A Markov basis connects every nonnegative integer fiber by signed moves through feasible intermediate tables \cite{ds}. Write $\mu_T$ for the smallest possible maximum degree, taking zero for the empty basis. Define $\mu_T^{\rm int}$ analogously when the available words are the nonempty intervals $0^a1^\ell0^b$ with $a+b+\ell=T$.

\lead{Moves on labelled panels}
For $T\ge2$, the smallest $k$ that suffices to connect all labelled panels with their summaries fixed, allowing any feasible change of at most $k$ rows per step, is exactly $\max(2,\mu_T)$. Indeed any such sequence projects to moves of degree at most $k$. Every word-count fiber admits a common ordering of row scores, so connectivity for labelled panels makes the finite set of all degree-at-most-$k$ moves a Markov basis after projection. Conversely, to lift a basis path, choose the required occurrences of each word being removed, then assign the replacement words within the same score classes. Finish by transposing pairs of equal-score rows to restore the desired labels. One row alone cannot change when column sums are fixed, and swapping the two distinct singleton words in a two-row panel shows the need for two.

\begin{theorem}\label{thm:degree}
For $m\ge1$ and $T\ge64m+7$,
\[
           \mu_T\ \ge\ \mu_T^{\rm int}\ \ge\ 14\cdot 2^m-12 .
\]
In fact there is a two-point fiber of word counts with disjoint supports, all its words covering a common column. Consequently $\mu_T^{\rm int}=2^{\Theta(T)}$.
\end{theorem}

For instance, $m=1$ gives degree at least 16 for $T=71$. The bound concerns the number of rows a move replaces as a function of $T$. The constructed panels have exponentially many rows. The bound gives no mixing-time estimate.

\subsection{Reduction to three projections}

The number of runs of ones summed over the panel is $\sum_t c_t-\sum_t d_t$. Every nonzero row contributes at least one. Therefore a fiber containing only positive row scores and admitting an interval realization consists entirely of interval words. This also proves $\mu_T\ge\mu_T^{\rm int}$, since a full basis restricted to moves on these words connects every interval fiber.

Index the interval table by its two offsets $(a,b)$, the counts of leading and trailing zeros. In the interval model \eqref{eq:model} on word counts is equivalent to fixing the histograms of $a$, $b$ and $a+b$. The first is given by $c_1$ at zero and $c_{a+1}-d_a$ at $a>0$. The second is given by $c_T$ at zero and $c_{T-b}-d_{T-b}$ at $b>0$. The third is the reversed score histogram. Conversely starts and ends recover all column sizes and flows. The model is therefore a triangular contingency table with three directions of line sums \cite{brunetti,xray}.

We construct first a three-way table with a unique direction of variation. We then encode it in the three projections using only $O(m)$ columns. Universality results for three-way tables \cite{dlo} motivate the first step. The second is related to the projection in Li, Liu and Yao \cite[Proposition 5.4]{xray}. Keeping the range linear is important for the exponential bound.

\subsection{A chain of rectangle relations}\label{sec:rectangle}

Use a grid of unit cells with indices $0\le i<3$, $0\le j<2m$. All rectangle ranges below are half open. For $h=0,\ldots,m-1$ put $t=2h$. In order, take the following six rectangles for each $h$, followed by a final singleton $X_m=\{(1,2m-1)\}$.
\begin{equation}\label{eq:rectangles}
\begin{array}{ll}
 X_h=[0,3)\times[\max(0,t-1),t+1), &D_h=\{(1,t)\},\\
 Y_h=[0,2)\times[t,t+2),          &E_h=\{(0,t+1)\},\\
 Z_h=[1,3)\times[t,t+2),          &F_h=\{(2,t+1)\}.
\end{array}
\end{equation}
More precisely their layer indices $k=6h,\ldots,6h+5$ refer to $X_h,D_h,Y_h,Z_h,E_h,F_h$ in that order, and $k=6m$ refers to $X_m$.

\figblock{
\begin{tikzpicture}[x=.89cm,y=.69cm]
\foreach \i/\name/\x in {0/{$X_h$}/0,1/{$Y_h$}/5,2/{$Z_h$}/10}{
 \begin{scope}[shift={(\x,0)}]
  \ifcase\i \fill[mist] (0,0) rectangle (2,3);
  \or \fill[mist] (1,1) rectangle (3,3);
  \or \fill[mist] (1,0) rectangle (3,2);\fi
  \foreach \p in {0,1,2,3}{\draw[black!40] (\p,0) -- (\p,3) (0,\p) -- (3,\p);}
  \ifcase\i \draw[sea,very thick] (0,0) rectangle (2,3);
  \or \draw[sea,very thick] (1,1) rectangle (3,3);
  \or \draw[sea,very thick] (1,0) rectangle (3,2);\fi
  \foreach \xv/\yv/\txt in {.5/1.5/{C_{h-1}},1.5/2.5/{A_h},1.5/.5/{B_h},2.5/1.5/{C_h}}{
     \node[font=\small] at (\xv,\yv){$\txt$};}
  \foreach \xv/\yv/\txt in {1.5/1.5/{D_h},2.5/2.5/{E_h},2.5/.5/{F_h}}{
     \node[font=\scriptsize,text=brick] at (\xv,\yv){$\txt$};}
  \node at (1.5,3.46) {\name};
  \foreach \v/\l in {.5/{t-1},1.5/t,2.5/{t+1}}{\node[below,font=\scriptsize] at (\v,0){$\l$};}
 \end{scope}
}
\end{tikzpicture}
}{\label{fig:rect}Three rectangles in an interior stage. The singleton rectangles $D_h,E_h,F_h$ absorb the remaining equations. The middle cell $C_h$ also belongs to $X_{h+1}$.}

\begin{lemma}\label{lem:rect}
The rectangle indicators have a one-dimensional space of relations. A primitive relation $\lambda$ assigns coefficients
\[
 (2^h,2^h,-2^h,-2^h,q_h,q_h),\qquad
 q_h=\begin{cases}-2^h& h<m-1,\\ 2^h& h=m-1,\end{cases}
 \qquad \lambda_{6m}=2^m .
\]
\end{lemma}
\begin{proof}
Denote coefficients of $X_h,Y_h,Z_h$ by $x_h,y_h,z_h$. At the cells $A_h=(0,2h)$ and $B_h=(2,2h)$, vanishing gives $y_h=z_h=-x_h$. At $C_h=(1,2h+1)$ we obtain $x_{h+1}=-y_h-z_h=2x_h$, including at the final singleton. The other cells each have a unique singleton available to cancel their sum. At $D_h$ this gives $x_h$. At $E_h,F_h$ the next $X$ contributes $2x_h$ except at the last stage, giving the stated signs. Normalize by $x_0=1$.
\end{proof}

For each rectangle $[u,v)\times[l,r)$ take its signed corner matrix
\[
             Q_k=(\mathbf e_u-\mathbf e_v)(\mathbf e_l-\mathbf e_r)^\top
\]
on $0\le i\le3$, $0\le j\le2m$, with $\mathbf e$ a unit vector. Its double prefix sums equal the rectangle indicator, and differencing recovers the corners. Thus Lemma~\ref{lem:rect} gives exactly the relations among the $Q_k$.

\begin{lemma}\label{lem:3way}
The three-way array $V_{ijk}=\lambda_k Q_k(i,j)$ has positive and negative parts that are the only nonnegative integer tables with their common two-way margins. Each part has mass $14\cdot 2^m-12$.
\end{lemma}
\begin{proof}
The corner matrices have zero row and column sums, and $\sum_k\lambda_k Q_k=0$. So the two parts share all three pair margins. In layer $k$, the margins involving $k$ force support on the four corners. Differences with zero layer margins are scalar multiples of $Q_k$. The remaining margin imposes the relation of Lemma~\ref{lem:rect}. Every table lies on $V^-+\theta V$. Nonnegativity gives $0\le\theta\le1$, and a unit entry in layer zero forces $\theta$ integral. The mass of either part is
$2\sum_k|\lambda_k|=2(6(2^m-1)+2^m)$.
\end{proof}

\subsection{Encoding the layers without a quadratic increase in length}

Map each triple to an offset pair by
\begin{equation}\label{eq:code}
                a=20j+i,\qquad b=4k+3-i .
\end{equation}
Both are nonnegative. Since $a\le40m+3$ and $b\le24m+3$, every word covers column $40m+4$ when $T\ge64m+7$. The projections on $a,b$ encode $(i,j),(i,k)$, respectively. The sum $a+b=4(5j+k)+3$ encodes a projection of $(j,k)$ in which collisions might occur. The next argument rules them out even in competing realizations.

\begin{lemma}\label{lem:encode}
The images of the two arrays in Lemma~\ref{lem:3way} are the only integer tables on the nonnegative offset grid with nonnegative counts and those three projections.
\end{lemma}
\begin{proof}
Write $D=3j-k$ and $S=5j+k$. At a corner, $j$ is one of the two endpoints of the second range in \eqref{eq:rectangles}. Substitution gives the following values, with the interior $X_h$ column applying when $0<h<m$.
\begin{equation}\label{eq:band}
\begin{array}{c|cccccccc}
 \text{Layer} & X_0 & X_h & D_h & Y_h & Z_h & E_h & F_h & X_m\\
 \hline
 D & 0,3 & -3,3 & -1,2 & -2,4 & -3,3 & -1,2 & -2,1 & -3,0
\end{array}
\end{equation}
Thus $-3\le D\le4$ on the original support. At fixed $S$, changing $(j,k)$ changes $D=8j-S$ by a nonzero multiple of eight. Hence $|2D-1|\le7$ for the original pair and $|2D-1|\ge9$ for every alternative.

In any competitor the $a$ and $b$ margins decode $(i,j)$ and $(i',k)$. Since $a+b\equiv3\bmod 4$ and $i,i'\in\{0,1,2,3\}$, we have $i=i'$ and recover $S=(a+b-3)/4$. The three projections fix the individual distributions of $j,k,S$. By
\[
                   5D^2=120j^2+8k^2-3S^2
\]
they fix the sums of $D$ and $D^2$, hence also of $(2D-1)^2$. Every occurrence already attains its unique minimum over pairs for that $S$. No pair can change, so we recover the entire $(j,k)$ margin. The map is injective and Lemma~\ref{lem:3way} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
By Lemma~\ref{lem:encode}, the fiber of interval-word frequencies has exactly two points. Their supports are disjoint by injectivity. Any connecting set must contain their difference up to sign, of degree their common mass. The run-count argument gives the same obstruction in the full model.

For the upper bound, consider any integer matrix of rank $\rho$ with $p$ columns of Euclidean norm at most $C\ge1$. A support-minimal nonzero kernel direction, scaled to a primitive integer vector, has at most $\rho+1$ nonzero entries, each bounded in absolute value by $C^\rho$. This follows from the cofactor formula on a minimal dependence and Hadamard's inequality.

Intersect the real kernel with a closed orthant. Its extreme rays are support-minimal, since otherwise a small perturbation in both directions on the support contradicts extremality. By conic Carathéodory each vector in this cone is a nonnegative combination of at most $p$ primitive ray generators. An indecomposable nonzero integer vector in the cone is either a generator or has all coefficients below one, since otherwise one could subtract a generator. Its $\ell_1$ norm is at most $p(\rho+1)C^\rho$. Such vectors over all orthants connect every fiber by decomposing differences without sign cancellations.

For the interval model, the three-projection matrix has $p=T(T+1)/2$, $\rho\le3T$ and $C=\sqrt3$. Degree equals half the $\ell_1$ norm, giving $2^{O(T)}$. Taking $m=\lfloor(T-7)/64\rfloor$ for large $T$ completes the proof.
\end{proof}

There may be many labelled matrices above each count table. In this example every passage from one class to the other must nevertheless replace the word of every row. The obstruction persists even if labels can be permuted freely within score classes.

\section{Conditional tests for the Portal Project}\label{sec:data}

\subsection{From trap records to panels}

We used the Portal Project's rodent records from the Chihuahuan Desert \cite{portal}, snapshot \texttt{8d6da3e}. The data describe detections in traps, including some incidental captures. We selected identified target rodents using the species dictionary (\texttt{rodent} and \texttt{censustarget} equal to one, \texttt{unidentified} equal to zero). In particular \texttt{NA} denotes \emph{Neotoma albigula}. We read it as a species code.

The record starts in July 1977. The last three survey periods of 2025 have no plots passing our quality filter in this snapshot. For each census year from 1978 through 2024 we took the positive survey periods listed by census date in \texttt{moon\_dates.csv}. Within that year we used the intersection of plots sampled in every period with quality flag one and effort 49. Each bit records at least one detection on those plots. We dropped all-zero rows for storage. We excluded 2001, 2018 and 2022 because that intersection was empty, and 2020 because there were only two censuses. The resulting 43 annual panels contain 5--13 censuses, 6--17 detected species and 9--24 retained plots per year. The retained plots can change from one year to the next.

The calculations are exploratory. The sampling unit is a year-specific panel, pooled across its retained plots and their treatments. A non-detection may reflect trapping or abundance as well as absence. Time in the main analysis is census order. We examine the effects of irregular gaps, plot coverage and annual boundaries below.

\subsection{Can local moves reach the whole fiber?}\label{sec:connected}

The annual panel for 2015 has only two feasible outcomes. Removing its twelve all-one rows leaves four distinct scores, $(10,2,7,6)$. We checked both outcomes by filtering all 17,164 matrices with the given row and column totals. Figure~\ref{fig:pair} shows that every remaining row must change at once. The two reduced row-pattern tables have disjoint supports, so this also certifies $\mu_{11}\ge4$.

\figblock{\begin{tikzpicture}[x=.465cm,y=.47cm,font=\footnotesize]
\node[above] at (5.49,.8) {Observed, $R=3$};
\node[font=\scriptsize] at (0.46,.4) {1};
\node[font=\scriptsize] at (1.46,.4) {2};
\node[font=\scriptsize] at (2.46,.4) {3};
\node[font=\scriptsize] at (3.46,.4) {4};
\node[font=\scriptsize] at (4.46,.4) {5};
\node[font=\scriptsize] at (5.46,.4) {6};
\node[font=\scriptsize] at (6.46,.4) {7};
\node[font=\scriptsize] at (7.46,.4) {8};
\node[font=\scriptsize] at (8.46,.4) {9};
\node[font=\scriptsize] at (9.46,.4) {10};
\node[font=\scriptsize] at (10.46,.4) {11};
\node[left] at (0,-0.55) {\texttt{NA}};
\fill[sea] (0,-1) rectangle ++(.92,.92);
\fill[sea] (1,-1) rectangle ++(.92,.92);
\fill[sea] (2,-1) rectangle ++(.92,.92);
\fill[sea] (3,-1) rectangle ++(.92,.92);
\fill[black!10] (4,-1) rectangle ++(.92,.92);
\draw[brick,very thick] (4.04,-0.96) rectangle ++(.84,.84);
\fill[sea] (5,-1) rectangle ++(.92,.92);
\fill[sea] (6,-1) rectangle ++(.92,.92);
\fill[sea] (7,-1) rectangle ++(.92,.92);
\fill[sea] (8,-1) rectangle ++(.92,.92);
\fill[sea] (9,-1) rectangle ++(.92,.92);
\draw[brick,very thick] (9.04,-0.96) rectangle ++(.84,.84);
\fill[sea] (10,-1) rectangle ++(.92,.92);
\node[left] at (0,-1.55) {\texttt{PL}};
\fill[black!10] (0,-2) rectangle ++(.92,.92);
\fill[black!10] (1,-2) rectangle ++(.92,.92);
\fill[black!10] (2,-2) rectangle ++(.92,.92);
\fill[black!10] (3,-2) rectangle ++(.92,.92);
\fill[black!10] (4,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (4.04,-1.96) rectangle ++(.84,.84);
\fill[black!10] (5,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (5.04,-1.96) rectangle ++(.84,.84);
\fill[black!10] (6,-2) rectangle ++(.92,.92);
\fill[black!10] (7,-2) rectangle ++(.92,.92);
\fill[sea] (8,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (8.04,-1.96) rectangle ++(.84,.84);
\fill[black!10] (9,-2) rectangle ++(.92,.92);
\fill[sea] (10,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (10.04,-1.96) rectangle ++(.84,.84);
\node[left] at (0,-2.55) {\texttt{PM}};
\fill[black!10] (0,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (0.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (1,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (1.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (2,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (2.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (3,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (3.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (4,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (4.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (5,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (5.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (6,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (6.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (7,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (7.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (8,-3) rectangle ++(.92,.92);
\fill[sea] (9,-3) rectangle ++(.92,.92);
\fill[sea] (10,-3) rectangle ++(.92,.92);
\node[left] at (0,-3.55) {\texttt{RO}};
\fill[sea] (0,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (0.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (1,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (1.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (2,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (2.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (3,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (3.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (4,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (4.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (5,-4) rectangle ++(.92,.92);
\fill[black!10] (6,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (6.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (7,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (7.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (8,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (8.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (9,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (9.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (10,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (10.04,-3.96) rectangle ++(.84,.84);
\node[above] at (20.490000000000002,.8) {Alternative, $R=1$};
\node[font=\scriptsize] at (15.46,.4) {1};
\node[font=\scriptsize] at (16.46,.4) {2};
\node[font=\scriptsize] at (17.46,.4) {3};
\node[font=\scriptsize] at (18.46,.4) {4};
\node[font=\scriptsize] at (19.46,.4) {5};
\node[font=\scriptsize] at (20.46,.4) {6};
\node[font=\scriptsize] at (21.46,.4) {7};
\node[font=\scriptsize] at (22.46,.4) {8};
\node[font=\scriptsize] at (23.46,.4) {9};
\node[font=\scriptsize] at (24.46,.4) {10};
\node[font=\scriptsize] at (25.46,.4) {11};
\node[left] at (15,-0.55) {\texttt{NA}};
\fill[sea] (15,-1) rectangle ++(.92,.92);
\fill[sea] (16,-1) rectangle ++(.92,.92);
\fill[sea] (17,-1) rectangle ++(.92,.92);
\fill[sea] (18,-1) rectangle ++(.92,.92);
\fill[sea] (19,-1) rectangle ++(.92,.92);
\draw[brick,very thick] (19.04,-0.96) rectangle ++(.84,.84);
\fill[sea] (20,-1) rectangle ++(.92,.92);
\fill[sea] (21,-1) rectangle ++(.92,.92);
\fill[sea] (22,-1) rectangle ++(.92,.92);
\fill[sea] (23,-1) rectangle ++(.92,.92);
\fill[black!10] (24,-1) rectangle ++(.92,.92);
\draw[brick,very thick] (24.04,-0.96) rectangle ++(.84,.84);
\fill[sea] (25,-1) rectangle ++(.92,.92);
\node[left] at (15,-1.55) {\texttt{PL}};
\fill[black!10] (15,-2) rectangle ++(.92,.92);
\fill[black!10] (16,-2) rectangle ++(.92,.92);
\fill[black!10] (17,-2) rectangle ++(.92,.92);
\fill[black!10] (18,-2) rectangle ++(.92,.92);
\fill[sea] (19,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (19.04,-1.96) rectangle ++(.84,.84);
\fill[sea] (20,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (20.04,-1.96) rectangle ++(.84,.84);
\fill[black!10] (21,-2) rectangle ++(.92,.92);
\fill[black!10] (22,-2) rectangle ++(.92,.92);
\fill[black!10] (23,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (23.04,-1.96) rectangle ++(.84,.84);
\fill[black!10] (24,-2) rectangle ++(.92,.92);
\fill[black!10] (25,-2) rectangle ++(.92,.92);
\draw[brick,very thick] (25.04,-1.96) rectangle ++(.84,.84);
\node[left] at (15,-2.55) {\texttt{PM}};
\fill[sea] (15,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (15.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (16,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (16.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (17,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (17.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (18,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (18.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (19,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (19.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (20,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (20.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (21,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (21.04,-2.96) rectangle ++(.84,.84);
\fill[black!10] (22,-3) rectangle ++(.92,.92);
\draw[brick,very thick] (22.04,-2.96) rectangle ++(.84,.84);
\fill[sea] (23,-3) rectangle ++(.92,.92);
\fill[sea] (24,-3) rectangle ++(.92,.92);
\fill[sea] (25,-3) rectangle ++(.92,.92);
\node[left] at (15,-3.55) {\texttt{RO}};
\fill[black!10] (15,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (15.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (16,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (16.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (17,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (17.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (18,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (18.04,-3.96) rectangle ++(.84,.84);
\fill[black!10] (19,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (19.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (20,-4) rectangle ++(.92,.92);
\fill[sea] (21,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (21.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (22,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (22.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (23,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (23.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (24,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (24.04,-3.96) rectangle ++(.84,.84);
\fill[sea] (25,-4) rectangle ++(.92,.92);
\draw[brick,very thick] (25.04,-3.96) rectangle ++(.84,.84);
\end{tikzpicture}
}{\label{fig:pair}The entire 2015 fiber after removal of constant rows. Dark cells are detections, outlined cells differ between panels. Each row has its original species code. No change involving at most three rows is possible.}

We examined all annual fibers with $2\le N\le50{,}000$ to keep exhaustive enumeration manageable. In a switch graph, two labelled matrices are neighbors if they differ by one feasible checkerboard switch on two rows and two columns. In a second graph, a move may rewrite any two rows while preserving all the summaries. We grouped matrices by their rows outside each chosen pair. Each group is a clique for arbitrary two-row moves, and pairs at Hamming distance four within it give exactly the switches. Repeating the grouping with larger subsets gives the least number of rows sufficient for connectivity.

Among 29 such baseline fibers, 21 had disconnected switch graphs. Five remained disconnected even with arbitrary two-row moves. Four required three rows and the 2015 example required four. With endpoints fixed, among 35 eligible fibers the corresponding numbers of disconnected graphs were 16 and nine, with seven requiring three rows and two requiring four. These fractions describe a size-selected subset of years.

In 1985 the baseline fiber had 1,071 matrices and 23 switch components. The component of the observation contained 30 matrices. Within that component the upper tail for $R$ was $12/30$, compared with $99/1{,}071$ in the full fiber. Even perfect equilibration within the component would answer a different conditional question.

\subsection{How much rejection would be required?}

Two simpler distributions give benchmarks. If $N_{\rm mar}$ counts matrices with $r,c$ alone, an independent fixed-margin proposal passes with probability $N/N_{\rm mar}$. For the second proposal, first remove constant rows. Draw a uniform first column, then independently choose the required gains and retained ones uniformly within their current groups. This generates all
\[
 N_{\rm path}=\binom n{c_1}\prod_{t<T}\binom{c_t}{d_t}
                                     \binom{n-c_t}{c_{t+1}-d_t}
\]
labelled panels with those transition tables with equal probability. To give this proposal a better chance, accept the \emph{multiset} of remaining row scores, then assign compatible labels uniformly. There are $J=n!/\prod_j n_j!$ score assignments of equal size $N$, so acceptance is $JN/N_{\rm path}$. Uniform relabelling gives the required conditional law by symmetry.

Across the 43 years, the median expected numbers of proposals per accepted panel were $8{,}582$ for margins first and $615.54$ for transitions first. Even choosing the better method separately for each year gives median $588$. The costs differ greatly by panel. In 1989 the fiber had just three elements among $255{,}261{,}636$ fixed-margin matrices, yet the second proposal needed only 400 trials on average. In 2017 the two expected costs were $7.08$ million and $9.62$ million. These values come from exact count ratios rounded for display. They measure proposals per acceptance.

The distinction can be exponential even for three rows. Take $T=3m$, row totals $m$, column totals one and all $d_t=0$. Concatenating independently chosen $ABC$ and $ACB$ blocks gives at least $2^m$ outcomes, while at most $3\cdot2^{T-1}$ words avoid equal neighbors. There are at least $3^T/\binom{T+2}{2}$ fixed-margin words since the balanced multinomial coefficient is largest. Thus the margin-first acceptance probability is $O(T^2(2/3)^T)$ even though the column recursion is polynomial for three rows.

\subsection{Computational behavior}

\tabblock{%
\begin{tabular}{rrrrrrr}
\toprule
Year & $n$ & $T$ & $H$ & $N$ & States & Live arcs\\
\midrule
1989 &16&12&11&3&15&6\\
1990 &15&13&24&204\,198&1\,654&1\,812\\
2000 &10&11&18&282&220&123\\
2014 &16&12&42&5\,235\,070\,104&9\,156&27\,028\\
2016 &16&12&32&5\,539\,389\,804&21\,967&32\,039\\
2017 &16&13&52&310\,136\,377\,698\,012&136\,229&398\,485\\
2021 &6&5&3&1&4&4\\
\bottomrule
\end{tabular}
}{\label{tab:years}Selected annual panels. Here $n$ counts detected species before constant rows are removed. States include nonterminal states with zero completions, whereas live arcs count only transitions on successful paths.}

Table~\ref{tab:years} illustrates why neither the number of changes nor the number of outcomes alone predicts running time. The median $N$ was 1,884. Seven years had fewer than ten outcomes, including two singletons. The reversal statistic was constant in four years.

The greedy counter volume was smaller than the switch volume on 42 panels and equal on one. The median ratio $G_{\rm sw}/G_*$ was $5.83$. For a resource-limited comparison we built each sparse row table when its volume was at most 120,000. This covered 36 panels with greedy selection and 28 with switches. Every count agreed with the column table. Of the 28 paired comparisons, the greedy basis visited fewer states in 19. Its guaranteed volume advantage does not imply a pointwise runtime advantage. For example, in 1983 it visited 4,345 states against 2,809 for the switch basis. In 2017 even the smaller volume was $3{,}224{,}862{,}720$, and we used only the column recursion.

Contraction removed at least one column in 29 of the 43 panels. On all 43 the two greedy volumes agreed, as predicted in Section~\ref{sec:blocks}. Across the 36 paired full and contracted greedy tables, the total state count fell from 3,270,948 to 3,158,603. The short runs in these data allow modest savings. The compressed guarantee also covers extremely long runs. For example, lengths $(2^{200},2,3)$ with row scores $(2^{200}+3,2)$, unit column totals and zero boundary overlaps have one solution, found in six nonterminal states.

\tabblock{%
\begin{tabular}{rrrrr}
\toprule
Year & Build (s) & 9,999 draws (s) & Exact law (s) & Joins\\
\midrule
2000 & 0.0027 & 0.644 & 0.0035 & 162\\
2014 & 0.150 & 1.875 & 0.755 & 121\,276\\
2016 & 0.220 & 2.006 & 0.957 & 95\,090\\
2017 & 2.633 & 4.316 & 11.630 & 2\,597\,776\\
\bottomrule
\end{tabular}
}{\label{tab:time}Column recursion. Entries are medians of five wall-clock runs on an Apple M4 with 16 GB memory, CPython 3.15.2. Draw times include construction of cumulative choices on first use and output of the matrices, excluding calculation of test statistics. The exact-law column is additional time after counting. Each join pairs an outgoing live arc with a distinct incoming switch-count vector after merging messages.}

We choose the direction with the smaller product of successive partial products in $N_{\rm path}$, a heuristic for early branching. Ties favor the original order. The opposite direction reproduced every annual reversal distribution, including those with both endpoints fixed. The supplement reports the search sizes. On the largest fiber, 9,999 samples took about 4.3 seconds after counting (Table~\ref{tab:time}).

For a check by enumeration, the 2000 frequencies of $R=2,\ldots,8$ are
\[
                   (6,30,76,80,58,30,2).
\]
The observed $R=6$ gives $90/282=0.31915$ to five decimal places. All 282 matrices were also recovered by decoding the consecutive ranks of Theorem~\ref{thm:row}.

\subsection{What conditioning on turnover buys}\label{sec:calibration}

The 2000 margins permit a direct comparison of test sizes. Enumerating the $165{,}666$ matrices with those row and column totals gives 1,591 distinct overlap vectors. On this fixed-margin set consider the law
\[
                 \Pr_{\eta,q}(X=x\mid r,c)\ \propto\
                 \eta^{\sum_t d_t(x)}q^{R(x)},\qquad \eta,q>0 .
\]
At $q=1$ this is a subfamily of the proposed null, with common adjacent effect $\log\eta$. In this calculation we integrate over the possible $d$ vectors. A margin-only test uses the uniform reference over all $165{,}666$ matrices for every observation. A conditional test uses the reference specific to its observed $d$. By \eqref{eq:lag}, $R$ and $L$ give the same conditional rejection region but different margin-only regions.

\tabblock{%
\begin{tabular}{rrrrrr}
\toprule
 &\multicolumn{3}{c}{Rejection probability at $q=1$}
 &\multicolumn{2}{c}{Power at $q=2$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}
$\eta$ & Margins $R$ & Margins $L$ & Conditional & Conditional & Randomized\\
\midrule
$1/4$ & .4088 & .0312 & .0107 & .0277 & .1121\\
$1/2$ & .1764 & .0157 & .0123 & .0321 & .1196\\
$1$   & .0484 & .0113 & .0129 & .0411 & .1294\\
$2$   & .0079 & .0191 & .0123 & .0527 & .1392\\
$4$   & .0007 & .0544 & .0105 & .0580 & .1434\\
$8$   & .00003 & .1476 & .0071 & .0509 & .1350\\
\bottomrule
\end{tabular}
}{\label{tab:calibration}Exact operating characteristics at nominal level 0.05, rounded. The first four probability columns use inclusive upper tails. The final column uses a randomized conditional test that has size exactly 0.05 at every $\eta$.}

At $\eta=1/4$ the uniform margin-only test of reversals rejects about 41\% of the time under the enlarged null. At $\eta=8$ the margin-only lag test rejects about 15\% of the time. These tests are calibrated for the narrower null $\eta=1$. The conditional test controls size throughout, at a cost in power from discreteness. One can randomize at the cutoff within each fiber, taking all larger values and just the fraction of the cutoff mass needed to attain 0.05. Table~\ref{tab:calibration} gives both versions under a twofold tilt per reversal. In the data analysis we retain the inclusive convention.

\subsection{Pooled tests and annual boundary assumptions}

For year $y$, let $R_y$ count reversals inside that year. We also use the total number of checkerboard units \cite{stone}
\begin{equation}
 C_y=\sum_{i<j}(r_{yi}-o_{yij})(r_{yj}-o_{yij}),\qquad
 o_{yij}=\sum_t X_{yit}X_{yjt}.
\end{equation}
The summand counts unordered pairs of occasions on which two species are detected in opposite, exclusive patterns. We use the raw sum across pairs and years, so years with more opportunities can contribute more. Restoring undetected species as all-zero rows leaves both statistics unchanged. We use upper tails for both. The checkerboard statistic needs the identities of pairs across the panel, information absent from the grouped states. We evaluate it on sampled labelled panels.

The baseline joint null multiplies \eqref{eq:exp} over years, with separate nuisance parameters in every year. We condition on each year's summaries. This yields a product of uniform annual laws. A second model permits a nonnegative multiplicative factor depending jointly on the first and last columns of all years, positive at the observed endpoints. Conditioning on those columns makes the factor constant and again gives a product of conditional laws. This allows interactions across years through the specified endpoints. Dependence involving unconditioned interiors of different years is outside this model.

For the reversal count we also consider a third model that conditions on persistence within rows, described below. For $R_{\rm total}=\sum_y R_y$ we multiply the annual count polynomials, then divide the upper-tail sum by their product evaluated at one. For $C_{\rm total}=\sum_y C_y$ we generate 9,999 independent replicates of the joint panel under the first two models. We also compute simulated ranks for $R_{\rm total}$ on those same draws.

\tabblock{%
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Statistic and conditioning & Observed & Range & Mean & SD & Upper tail\\
\midrule
$R_{\rm total}$, annual $r,c,d$ & 301 & 153--395 & 265.33 & 6.83 & $1.395\cdot10^{-7}$\\
$R_{\rm total}$, plus endpoints  & 301 & 200--352 & 271.55 & 5.93 & $5.634\cdot10^{-7}$\\
$R_{\rm total}$, plus row $11$ counts & 301 & 251--326 & 287.40 & 4.07 & $0.0005479$\\
\addlinespace
$C_{\rm total}$, annual $r,c,d$ & 4\,375 & --- & 4\,279.76 & 31.25 & $0.0019$\\
$C_{\rm total}$, plus endpoints  & 4\,375 & --- & 4\,312.10 & 21.83 & $0.0031$\\
\bottomrule
\end{tabular}
}{\label{tab:tests}Pooled results with cumulative conditioning within each statistic. For reversals we report the minimum and maximum, moments and inclusive tail from the exact law. The checkerboard rows use simulation means, standard deviations with divisor $B$, and rank $p$-values \eqref{eq:p} from 18 and 30 simulated values at least as large as observed.}

\figblock{\begin{tikzpicture}[x=.25cm,y=.48cm,font=\footnotesize]
\foreach \a in {0,2,4,6,8}{
  \draw[black!14] (0,-\a)--(44,-\a);
  \ifnum\a=0 \node[left] at (0,0) {$1$};
  \else \node[left] at (0,-\a) {$10^{-\a}$};\fi}
\foreach \a in {260,270,280,290,300}{
  \draw[black!50] (\a-260,-8)--++(0,-.13) node[below,text=black] {\a};}
\draw[black!50] (0,0)--(0,-8)--(44,-8);
\node[below] at (22,-8.85) {Total reversals $r$};
\node[above right] at (0,.07) {$\Pr(R_{\rm total}\ge r\mid\text{summaries})$};
\draw[densely dashed,black!60] (0,-4)--(44,-4);
\node[above right] at (.3,-4) {Minimum rank $p$ with 9,999 draws};
\draw[black!45] (41,0)--(41,-8);
\node[above] at (41,.08) {Observed 301};
\draw[sea,thick,solid] plot coordinates {(0,-0.095286) (1,-0.119314) (2,-0.147593) (3,-0.180500) (4,-0.218396) (5,-0.261623) (6,-0.310500) (7,-0.365323) (8,-0.426367) (9,-0.493883) (10,-0.568102) (11,-0.649232) (12,-0.737465) (13,-0.832975) (14,-0.935918) (15,-1.046438) (16,-1.164664) (17,-1.290715) (18,-1.424698) (19,-1.566713) (20,-1.716849) (21,-1.875191) (22,-2.041813) (23,-2.216788) (24,-2.400181) (25,-2.592054) (26,-2.792466) (27,-3.001470) (28,-3.219118) (29,-3.445460) (30,-3.680543) (31,-3.924411) (32,-4.177110) (33,-4.438680) (34,-4.709164) (35,-4.988602) (36,-5.277034) (37,-5.574498) (38,-5.881034) (39,-6.196681) (40,-6.521476) (41,-6.855458) (42,-7.198666) (43,-7.551139) (44,-7.912916)};
\fill[sea] (41,-6.855458) circle (2pt);
\draw[brick,thick,dashed] plot coordinates {(0,-0.008855) (1,-0.013330) (2,-0.019569) (3,-0.028048) (4,-0.039297) (5,-0.053886) (6,-0.072410) (7,-0.095476) (8,-0.123689) (9,-0.157636) (10,-0.197876) (11,-0.244939) (12,-0.299314) (13,-0.361451) (14,-0.431760) (15,-0.510612) (16,-0.598342) (17,-0.695251) (18,-0.801610) (19,-0.917664) (20,-1.043634) (21,-1.179720) (22,-1.326105) (23,-1.482957) (24,-1.650434) (25,-1.828680) (26,-2.017834) (27,-2.218027) (28,-2.429387) (29,-2.652036) (30,-2.886096) (31,-3.131686) (32,-3.388927) (33,-3.657940) (34,-3.938847) (35,-4.231773) (36,-4.536847) (37,-4.854199) (38,-5.183967) (39,-5.526292) (40,-5.881321) (41,-6.249208) (42,-6.630113) (43,-7.024204) (44,-7.431657)};
\fill[brick] (41,-6.249208) circle (2pt);
\draw[sea,thick] (1,-5.8)--(4,-5.8) node[right,text=black] {Annual margins and overlaps};
\draw[brick,thick,dashed] (1,-6.9)--(4,-6.9) node[right,text=black] {Also fixing annual endpoints};
\end{tikzpicture}
}{\label{fig:tail}Exact upper tails at integer reversal totals, joined for readability. Neither simulation produced any value at least 301. With $B=9{,}999$, both rank tests report $10^{-4}$.}

For the checkerboard exceedance proportions, approximate Monte Carlo standard errors $\sqrt{\hat p(1-\hat p)/B}$ are $0.00042$ and $0.00055$, respectively, using $\hat p$ equal to the simulated fraction. Figure~\ref{fig:tail} shows why \eqref{eq:join} is useful for the more extreme reversal tails.

\lead{An effect scale for reversals}
Write $K=R_{\rm total}$ and let $g_k$ count panel sequences with $K=k$. Under a tilt by $q^K$ with $q>0$, the probability of total $k$ is $g_kq^k/\sum_jg_jq^j$. Two particular sequences with totals $k+1$ and $k$ have probability ratio $q$. This multiplier compares whole configurations.

With $\theta=\log q$, differentiating the finite sum and using an independent copy $K'$ gives
\[
 \frac{d}{d\theta}\E_q f(K)=\operatorname{Cov}_q(f(K),K)
 =\tfrac12\E_q[(f(K)-f(K'))(K-K')].
\]
For $f(K)=K$ the derivative is the variance. For the indicators of $K\ge301$ and $K\le301$ it is strictly positive and strictly negative, respectively. In all three models 301 lies strictly between the extremes in Table~\ref{tab:tests}. As $q$ goes from zero to infinity the law moves from concentration at the minimum to concentration at the maximum. The likelihood score in $\theta$ is $301-\E_q K$. It vanishes at a unique positive $q$. The upper and lower tails each equal $0.025$ at a unique $q$, giving the left and right endpoints, respectively.

Retain $q$ when both inclusive tails at the observation are at least $0.025$. Under the true $q$, observations with upper tail at most $\alpha$ form either the empty set or an upper tail of mass at most $\alpha$. The same holds for the lower tail. The union bound gives at least 95\% conditional coverage for each model before rounding. Rational bisection with exact signs gives $\widehat q=2.145$ with interval $[1.590,2.903]$ at baseline and $2.330$ with $[1.633,3.365]$ after fixing endpoints.

\lead{Sensitivity to the sampling design}
Restricting to the 18 years in which all 24 plots passed the effort filter, we observed 102 reversals. The exact upper tails were $0.0009535$ for annual summaries and $0.004334$ with endpoints fixed. Separately, retaining all years but scoring only triples with three consecutive new-moon indices left 372 of 404 possible census windows. Setting $z=1$ in \eqref{eq:local} at the excluded centers gives 278 observed reversals against means 243.09 and 248.62. The respective upper tails were $1.57\cdot10^{-7}$ and $3.26\cdot10^{-7}$.

\lead{Allowing species-specific persistence}
Consider a third null model. With the endpoints still fixed, give each row $i$ in each year its own interaction $\delta_i\sum_{t<T}X_{it}X_{i,t+1}$ in the log density. We therefore condition also on
\[
                 s_i^{11}=\sum_{t<T}X_{it}X_{i,t+1}.
\]
All four transition totals within that row are now fixed. For instance its total number of $10$ transitions is $r_i-X_{iT}-s_i^{11}$, and that of $01$ transitions is $r_i-X_{i1}-s_i^{11}$. The numbers of transitions at each time boundary remain fixed across rows. This permits variation in persistence by both species and time through additive effects on the log scale.

For these short panels we compute the exact law by splitting the product of row factors from Section~\ref{sec:grid} into two parts. Enumerate words satisfying each row's restrictions. For each part keep a polynomial $P_j(a,z)$ summing $z^R$ over its partial panels with transition-cell vector $a$, discarding vectors above the full target $M=(M_t)_t$. The complete count polynomial is
\[
                        \sum_{a\le M} P_1(a,z)P_2(M-a,z).
\]
Each labelled outcome contributes once because the split is a fixed partition of row labels. The implementation enumerates up to $2^T$ words and targets short series.

Across the 43 years, 10 fibers were singletons and 15 had constant $R_y$. The pooled conditional mean increased to 287.40 with standard deviation 4.07. The observed 301 had upper tail $0.0005479$. The estimate of the multiplier per extra reversal was $2.384$ with interval $[1.386,4.209]$. The conditional range narrowed from 200--352 to 251--326. The shift in the mean compares reference distributions and has no causal interpretation.

\lead{Decomposing the excess}
After examining the total, we separated its two components using Section~\ref{sec:lag}. A single detection between two non-detections ($010$) occurred 145 times. A one-census gap ($101$) occurred 156 times. Their baseline means were 126.78 and 138.54, with exact upper tails $0.000317$ and $0.000780$. Under the additional species-specific conditioning the means were 138.69 and 148.71, with upper tails $0.0222$ and $0.00754$. Both patterns contribute to the excess. Summing the joint frequencies by total reproduced the univariate law for every year under all three specifications.

These are diagnostics of explicit null models, with several exploratory comparisons and no multiplicity adjustment. The pooled records exhibit more immediate reversals than these models predict. Species-specific persistence, seasonality, changes in detection or habitat, and heterogeneity across plots can all affect this comparison. The tests do not identify a cause, establish competition or distinguish local extinction from failure to detect an animal.

\section{Scope and verification}\label{sec:discussion}

The algorithms exploit two different regularities. Few changes favor a short vector of small counters. Repeated residual totals favor the column recursion, which was effective even when the counter product was large. Neither bound guarantees practical performance for long panels with many active rows. The exponential lower bound applies to the degree of a universal Markov basis. It is not a lower bound on the cost of exact sampling on a given fiber. Conversely, the unit-column reduction rules out a general expected polynomial-time solution under the usual complexity assumption even when a starting matrix is available.

The strongest compression depends on the nuisance model. With additional species classes one can subdivide the histogram by class, at the price of more states. If the statistic of interest is fixed or almost fixed by the conditioning, a faster sampler cannot restore lost information. Reporting the size and support of the conditional law helps reveal such cases.

\lead{Independent checks}
The supplementary code enumerates every $3\times4$ binary matrix. There are 2,690 attainable triples $(r,c,d)$ among 8,506 targets satisfying the margin-total and local transition checks. The two counting methods of Section~\ref{sec:grid} returned zero on all 5,816 unattainable targets. On attainable targets we checked exhaustive unranking, the probability of each labelled path from the column sampler using exact fractions, and equality of the reversal histograms with enumeration. The column tests also covered all 3,912 fibers with endpoints pinned. For $2\times1$, $3\times3$ and $2\times6$ panels we tested all 110,778 combinations of attainable summaries and optional endpoint columns, including incompatible prescriptions, in both directions. Additional shapes, both time directions, and 107 small numerical matching instances are included. For the 1985, 2000 and 2015 baseline panels we also reconstructed the two local graphs from all pairs of matrices obtained by row unranking. The component counts, observed component sizes and tail counts agreed with the grouping calculation in Section~\ref{sec:connected}.

For the move construction we separately enumerated pairs of offsets compatible with positive marginal entries. We restricted them to the minimizers at each sum, verified that this set equals the union of the two supports, and computed the rank of the projection matrix on that set by exact elimination. The kernel had dimension one in all 13 tests, from $m=1$ through selected values up to $64$. These computations check the construction independently of the rectangle recurrence. For the graph application in Appendix~\ref{app:curvature} we built both forests explicitly at $m=1,2,3,4$ and verified their degree and curvature frequencies.

\lead{Reproducibility}
The supplement includes the annual input matrices, census dates, plot lists, code, exact distributions, seeds and timing runs. The data builder checks hashes of all four source files from \cite{portal}. The computations require only the Python standard library. The proofs obtain independent uniform integers from fair bits. The experiments use seeded pseudorandom streams for reproducibility. The main analysis seed for year $y$ is $73{,}000+y$, increased by $10{,}000$ with endpoints fixed.

\subsection*{Formal verification in Lean}
The Lean 4 development is available at
\url{https://github.com/satoof2/temporal-fiber}.
It formalizes the minimum-volume selection argument, exact counting and
uniform sampling by rank, and the finite-difference and compressed variants.
For the column method it relates the grouped recursion to labelled panels
and recovers the joint counts of the patterns $010$ and $101$.
The complexity development includes the counting and decision reductions
and the conditional consequences for randomized sampling.
The move-degree proofs cover the exponential lower bounds for both models,
the upper bound for the interval model, and the forest construction in
the appendix.

The sampling proofs assume independent fair bits. The resource bounds
use the random-access model with charges for address lengths. The dense
setup bound assumes a prepared pin table. Preprocessing and decoding
are verified separately, so these results do not certify a single
machine execution from raw requests through reconstruction of the panel.
Column sampling reuses precomputed cumulative tables. The propagation
bound starts with the live transition graph and its completion counts. The repository lists the hypotheses
and scope of the individual results. The empirical analysis, seeded runs
and timing measurements are outside the formalization.

\appendix
\section{An application to degree and curvature constraints}\label{app:curvature}

For graph sampling with fixed degree and curvature frequencies \cite{roost}, Coons and Zucal \cite[Section 2.3]{cz} study the matrix $B_\Delta$. They construct a primitive move of quadratic degree and ask after Corollary 3.6 whether the maximum grows exponentially.

For $1\le i\le j\le\Delta$, column $(i,j)$ is $(\mathbf e_i+\mathbf e_j,\mathbf e_{i+j})$. In a simple graph, let $J_{ij}$ count edges joining degrees $i,j$. The first part of $B_\Delta J$ counts incidences at degree $i$, twice for an edge within that class. Its total at $i$ is $i$ times the number of degree-$i$ vertices. The second part counts sums $i+j$, equivalently the unweighted Forman--Ricci curvatures $4-i-j$ \cite{cz}. Fix isolated vertices separately.

A primitive move is a nonzero integer kernel vector with no nontrivial sign-compatible decomposition. Write $g_\Delta$ for the largest primitive degree and $\nu_\Delta$ for the Markov degree of $B_\Delta$.

\begin{corollary}\label{cor:graph}
For $m\ge1$ and $\Delta\ge88m+11$,
\[
                  g_\Delta\ge\nu_\Delta\ge 14\cdot 2^m-12 .
\]
In particular $g_\Delta=2^{\Theta(\Delta)}$ and $\nu_\Delta=2^{\Theta(\Delta)}$. The maximum degree in the unique minimal Markov basis of the Lawrence lifting $\Lambda(B_\Delta)$ has the same exponential order. For $\Delta\ge176m+22$, the lower bound on the number of edges replaced in a single step also holds for connecting some families of labelled simple graphs of maximum degree at most $\Delta$, with prescribed vertex degrees and curvature frequencies.
\end{corollary}

\begin{proof}
Put $h=24m+4$ and send \eqref{eq:code} to $(u,v)=(b+1,2h+a)$, so $u\le h$ and $2h\le v\le88m+11$. Incidences encode the offset margins, and $u+v$ encodes the third projection. A competitor cannot use indices of zero incidence or pair two low indices, since all sums exceed $2h$. Total low incidence equals the number of edges. Each edge therefore has exactly one low index. Decoding recovers the original projections. Lemma~\ref{lem:encode} leaves just two tables with disjoint supports. Every Markov basis must contain their difference up to sign. It is primitive because a proper sign-compatible submove would give an intermediate table.

The primitive moves connect every fiber by conformal decomposition. The bound in the proof of Theorem~\ref{thm:degree} applies with $C=\sqrt5$, $\rho\le3\Delta-1$ and $p=\Delta(\Delta+1)/2$. Hence $g_\Delta\le p(\rho+1)C^\rho/2=2^{O(\Delta)}$. Taking $m=\lfloor(\Delta-11)/88\rfloor$ gives the matching exponential order. The Lawrence lifting assertion follows from \cite[Theorem 2.15 and equation (4)]{cz}, since $v\mapsto(v,-v)$ doubles the degree.

Double all indices. Realize each occurrence as an edge on two fresh vertices, attaching $d-1$ new leaves at each endpoint of assigned degree $d$. The two simple forests have the same numbers of vertices in each degree class, hence admit the same labelled degree sequence. Their leaf counts $J_{1d}$ agree. In any competitor, 1 is the only odd index and sum 2 is absent, so odd sums force each $J_{1d}$. Removing the leaf entries and halving the remaining indices recovers the two-point fiber. Any path between the forests must change the projected table. Since vertex degrees stay fixed, that step must delete at least $14\cdot 2^m-12$ edges.
\end{proof}

Each joint degree table may have many labelled graph realizations. The example allows disconnected graphs. The exact maximum primitive degree remains open.

\clearpage
\begingroup
\small\raggedright

\endgroup

\end{document}